\documentclass[11pt,a4paper]{article}
\usepackage[left=26mm,right=26mm,top=25mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={Common Recovery under All Relabelings: Exact Depth, Threshold Cost, and Rigid Binary Systems},pdfauthor={Chunqing Liu and Chuyu Liu},pdfkeywords={Common recovery; common realization; binary matroids; character spectrum; relabeling; Lipschitz decoding}}
\title{Common Recovery under All Relabelings: Exact Depth, Threshold Cost, and Rigid Binary Systems}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A direction measurement averages an unknown real function on a binary vector space along a nonempty word of labeled directions. We ask for one linear formula that recovers its value at the origin without knowing the labeling. Over all relabelings the least word length required is the number of distinct counts of directions on which a character equals one, provided no count is zero. We determine the optimal coefficient norm at this depth by interpolation in the binomial basis. A family obtained using at most \(b\) disjoint transpositions imposes exactly the full set of coefficient constraints through depth \(b\). We construct rigid graphic direction sets with three-connected matroids and underlying graphs of unbounded vertex connectivity. For any fixed \(q\ge2\), every nonempty subfamily of at most \(q\) markings in a suitable transposition family shares a depth-two formula of cost five; the entire family has a blind depth-two decoder of sharp Lipschitz constant five, yet its common linear depth grows linearly in the number of directions. On the same direction set the full relabeling family has exponentially large cost at its exact threshold.
\end{abstract}
\noindent\textbf{Keywords: }Common recovery; common realization; binary matroids; character spectrum; relabeling; Lipschitz decoding.\\
\textbf{2020 Mathematics Subject Classification: }Primary 41A65; Secondary 05B35, 05C50, 05D40.

\section{Model and results}

A triangle of directions already permits recovery from four readings when its labels are known. Does the absence of any symmetry in the direction table make such a short rule possible without the labeling? We give rigid tables for which the gap between the two questions is of order the number of directions. The obstruction is spectral for the full set of labelings, and a small neighborhood of one labeling already detects it at low degree.

In the single-system problem, the noise bound is determined by the least coefficient norm \cite[Sec.~1.1]{LL1}. Two-system blind and linear recovery are equivalent \cite[Thm.~3.1]{LL2}; the depth-two cost floor five and its equality criterion are already known \cite[Lem.~4.2 and Thm.~4.3]{LL2}. Short additive relations govern the depth-two single-system equations, whereas local agreement on restricted label sets need not control global stability \cite[Thms.~3.1 and 7.2]{LL3}. Here every label is present; it is the \emph{marking} that varies. An earlier construction \cite[Thm.~1.1 and Secs.~4--6]{LL4} gives arbitrarily large deletion-minimal depth-two conflicts connected by short circuits. With at least three markings the median of three deletion formulas uses at most twelve readings and has sharp Lipschitz constant five. Those matroids have a two-separation. Here we obtain three-connected rigid examples and quantify the \emph{least linear depth}; the new families are not asserted to be deletion-minimal.

We use classical polynomial symmetrization on Boolean layers \cite[Lem.~3.2]{BBC}, whose finite-degree closure is studied in \cite{Ven}. The additional information here is an exact threshold cost in the original observation coordinates, its transfer to actual transposition families, and its behavior on a rigid graph construction.

Let \(G\) be a finite vector space over \(\mathbb F_2\), and let \(D\subseteq G\setminus\{0\}\) be a nonempty set of distinct directions spanning \(G\). Set \(N=|D|\), fix an \(N\)-element label set \(L\), and let \(\mathcal U(D)\) be all bijections \(v:L\to D\). An actual marking family \(\mathcal F\) is a nonempty subset of this finite set. For every nonempty ordered word \(w=(i_1,\ldots,i_s)\), including repeated labels, the original observation is

\[
A_w^v f=2^{-s}\sum_{J\subseteq[s]}f\left(\sum_{j\in J}v(i_j)\right),
\qquad f:G\to\mathbb R.
\tag{1.1}\label{eq:1.1}
\]

A common linear formula of depth at most \(k\) uses one coefficient vector \(c_w\), independent of \(v\), such that \(\sum_wc_w A_w^v f=f(0)\) for every \(v\in\mathcal F\) and every real \(f\). Its cost is \(\sum_w|c_w|\) in these original coordinates. The empty word is unavailable. A blind decoder receives one original observation vector, without being told the marking that produced it. Write \(d(\mathcal F)\) for the least possible depth and \(\kappa_k(\mathcal F)\) for the least cost at depth at most \(k\), assigning infinity when infeasible. Depth measures the longest word; it is not a bound on the number of observations or the computation needed to evaluate a decoder.

For a character \(\chi:G\to\{1,-1\}\), define

\[
m_\chi=|\{d\in D:\chi(d)=1\}|,
\qquad M(D)=\{m_\chi:\chi\in\widehat G\},
\qquad h=|M(D)|.
\tag{1.2}\label{eq:1.2}
\]

The trivial character is included, so \(N\in M(D)\).

\subsection*{Theorem A. The universal guarantee and its exact threshold price}

If \(0\in M(D)\), even a single marking admits no decoder at any depth. If \(0\notin M(D)\), then

\[
\max_{\varnothing\ne\mathcal F\subseteq\mathcal U(D)}d(\mathcal F)
=d(\mathcal U(D))=h.
\tag{1.3}\label{eq:1.3}
\]

In particular, \emph{every marking family is guaranteed a common linear formula at depth \(k\) if and only if \(0\notin M(D)\) and \(h\le k\)}. The criterion is independent of any graph-connectivity assumption.

For the remainder of Theorem A assume \(0\notin M(D)\). Write \(\Delta F(x)=F(x+1)-F(x)\) and set

\[
Q(x)=\prod_{m\in M(D)}(1-x/m),\qquad
1-Q(x)=\sum_{j=1}^{h}\alpha_j\binom{x}{j},
\qquad \alpha_j=-\Delta^j Q(0).
\tag{1.4}\label{eq:1.4}
\]

Assigning coefficient \(\alpha_j\) to one representative word for each \(j\)-subset of labels gives a formula valid for all markings. It is optimal at depth \(h\), and

\[
\kappa_h(\mathcal U(D))
=\sum_{j=1}^{h}\binom Nj|\alpha_j|
=\max_{\mathcal F}\kappa_h(\mathcal F).
\tag{1.5}\label{eq:1.5}
\]

Every \(\alpha_j\) is nonzero, with sign \((-1)^{j-1}\). The invariant threshold polynomial is unique. A nonsymmetric optimal coefficient vector is not asserted to be unique.

For arbitrary prescribed \(k\ge h\), writing \(k'=\min(k,N)\), the full price is also characterized exactly by

\[
\kappa_k(\mathcal U(D))=
\min\left\{\sum_{j=1}^{k'}\binom Nj|a_j|:
\sum_{j=1}^{k'}a_j\binom mj=1\text{ for every }m\in M(D)\right\}.
\tag{1.6}\label{eq:1.6}
\]

Equation \eqref{eq:1.6} is a one-variable variational description; \eqref{eq:1.5} is the closed formula at the threshold. No enumeration of marking families is needed for either identity.

\subsection*{Corollary A1. The complete depth-two classification}

The universal common depth is two exactly when \(D\cup\{0\}\) is a subgroup of order at least four. In that case

\[
\frac3N\sum_{i\in L}A_i
-\frac4{N(N-1)}\sum_{i<j}A_{ij}=\operatorname{ev}_0,
\qquad \kappa_2(\mathcal U(D))=5.
\tag{1.7}\label{eq:1.7}
\]

The direction-set characterization also follows from Bonisoli's classification of equidistant linear codes \cite{Bon}. Indeed the code \(\{(\ell(d))_{d\in D}:\ell\in G^*\}\) has a single nonzero weight when \(h=2\). Its generator columns are the nonzero, distinct directions of \(D\); hence the repeated simplex block of that classification occurs only once. Section~2.4 gives a direct recovery-theoretic proof and the exact coefficients in \eqref{eq:1.7}.

The one-direction subgroup of order two is excluded: it never permits recovery.

\subsection*{Theorem B. A local family already imposes the full low-degree constraints}

Fix a reference marking \(v_0\). For \(b\ge1\), let \(\mathcal B_b\) consist of \(v_0\circ\pi\) for all permutations \(\pi\) that are products of at most \(b\) pairwise disjoint transpositions, including the identity. At every depth \(d\le b\), the entire set of feasible original coefficient vectors for \(\mathcal B_b\) equals the feasible set for \(\mathcal U(D)\). Thus their optimal costs agree at those depths, including infeasibility. In particular, if the full-orbit depth is \(h\), then

\[
\min(b+1,h)\le d(\mathcal B_b)\le h.
\tag{1.8}\label{eq:1.8}
\]

This assertion uses actual markings in \(\mathcal B_b\). It does not assume that validity on group generators implies validity on the generated group.

\subsection*{Theorem C. Absolute rigidity with an exact linear-depth spectrum}

Let \(n=2m+1\ge25\). On vertices \(0,\ldots,n-1\), let

\[
F_n=C_n+\{\{0,7\},\{3,12\}\},\qquad H_n=\overline{F_n},
\qquad D_n=\{e_u+e_v:uv\in E(H_n)\}.
\tag{1.9}\label{eq:1.9}
\]

Take \(G\) to be the even-weight subspace of \(\mathbb F_2^n\). Then

\[
N=|D_n|=\frac{(n-4)(n+1)}2=2m^2-m-3,
\qquad h_n=\frac{n^2+4n-5}{8}=\frac{m(m+3)}2.
\tag{1.10}\label{eq:1.10}
\]

The following hold simultaneously.

\par\noindent\textup{(1)}\enspace \(H_n\) has vertex connectivity exactly \(n-4\). The direction matroid is simple and three-connected, and its triangle relation hypergraph is connected.\par
\par\noindent\textup{(2)}\enspace For \emph{each individual marking}, every label self-map preserving the ternary addition relation is the identity. This is stronger than merely requiring a common family to have no nontrivial endomorphism.\par
\par\noindent\textup{(3)}\enspace Each individual marking has least linear depth two and optimal depth-two cost five.\par
\par\noindent\textup{(4)}\enspace The full marking family has least common linear depth exactly \(h_n\), so \(h_n/N\to1/4\).\par
\par\noindent\textup{(5)}\enspace Its original-coordinate price at that least depth satisfies\par

\[
(4/3)^{h_n}-1\le\kappa_{h_n}(\mathcal U(D_n))\le4^{h_n}-1.
\tag{1.11}\label{eq:1.11}
\]

In particular the threshold cost grows exponentially in \(N\).
\par\noindent\textup{(6)}\enspace The minimum number of directions meeting every triangle is exactly\par

\[
\tau_n=N-\lfloor n^2/4\rfloor+2=m^2-2m-1.
\tag{1.12}\label{eq:1.12}
\]

The graph connectivity in item 1 is not a claim of ordinary matroid connectivity above three. The matroid has triangles.

\subsection*{Theorem D. Arbitrary fixed local agreement with globally unbounded linear depth}

Use \(D_n\) from Theorem C. Choose

\[
2\le q\le\left\lfloor\frac{\tau_n-1}{2}\right\rfloor,
\qquad b=\left\lfloor\frac{\tau_n-1}{2q}\right\rfloor
=\left\lfloor\frac{m^2-2m-2}{2q}\right\rfloor.
\tag{1.13}\label{eq:1.13}
\]

For the local marking family \(\mathcal B_b\):

\par\noindent\textup{(1)}\enspace Every nonempty subfamily of at most \(q\) systems has a common depth-two formula whose optimal original cost is exactly five.\par
\par\noindent\textup{(2)}\enspace The entire family admits a blind nonlinear decoder of least possible depth two. At that depth the optimal global Lipschitz constant, from the maximum norm of the original observations to absolute error, is exactly five. Under errors bounded by \(\varepsilon\) in every original coordinate, the minimax worst error is exactly \(5\varepsilon\).\par
\par\noindent\textup{(3)}\enspace Nevertheless the least common \emph{linear} depth satisfies\par

\[
b+1\le d(\mathcal B_b)\le h_n.
\tag{1.14}\label{eq:1.14}
\]

For every fixed \(q\), this grows linearly in \(N\); the ratios in the lower and upper bounds tend to \(1/(4q)\) and \(1/4\), respectively.
\par\noindent\textup{(4)}\enspace Each individual table still has only the identity ternary-relation endomorphism, and all connectivity assertions of Theorem C still hold.\par

Thus no fixed order of local system agreement, even at the sharp cost five and with absolute individual rigidity and unbounded graph vertex connectivity, gives a uniform bound on the common linear recovery depth. Formula \eqref{eq:1.14} is an interval, not an exact value for this local family's first feasible depth. Formula \eqref{eq:1.11} applies to the full marking family and is not transferred to the local family.

\section{From original observations to the universal theorem}

\subsection{Compression preserves the optimum in the original norm}

Let \(X_i^v=(I+T_{v(i)})/2\), where \(T_d f(x)=f(x+d)\). These operators commute and are idempotent because \(2d=0\). Their product at zero is precisely \eqref{eq:1.1}. Consequently every word equals the observation for its nonempty support. Adding all coefficients with the same support cannot increase their absolute sum, simultaneously for every marking. Conversely, put a subset coefficient on one selected ordering of that subset and zero on all its other words. This lifts a subset formula with exactly the same cost. Hence the infimum in original words and in nonempty squarefree supports is identical. Dependencies special to one marking are not used in this argument.

For \(Z_{v,\chi}=\{i:\chi(v(i))=1\}\), character evaluation gives

\[
A_w^v\chi=\mathbf1_{\operatorname{supp}(w)\subseteq Z_{v,\chi}}.
\tag{2.1}\label{eq:2.1}
\]

Since the real characters form a basis and \(\chi(0)=1\), a common formula with subset coefficients \(a_S\) is equivalent to

\[
P(z)=\sum_{1\le|S|\le\min(k,N)}a_S\prod_{i\in S}z_i,
\qquad P(\mathbf1_{Z_{v,\chi}})=1
\quad\text{for every actual }(v,\chi).
\tag{2.2}\label{eq:2.2}
\]

When every mask is nonempty, \eqref{eq:2.2} is the degree-truncated incidence system for inclusion--exclusion vectors \cite[Lem.~2.1]{GMT}: labels index the sets of masks containing them. Columns with empty intersections may be discarded. The norm minimized here is the norm of the original word coefficients, by the preceding compression.

This also gives an exact general criterion for an arbitrary marking family: there must be a multilinear polynomial \(R=1-P\) of degree at most \(k\), with \(R(0)=1\), vanishing on its actual character masks. This is a specialization of bounded-degree polynomial separation, not a new definition of algebraic closure. It distinguishes arbitrary families, which need not be symmetric, from the universal guarantee.

If an empty mask occurs, its character has every nonempty reading zero and target one. It is indistinguishable from the zero function, excluding all decoders. Otherwise all counts in \(M(D)\) are positive. A nonempty distinct direction set has at least two different counts: the trivial character gives \(N\), while some character negates some nonzero direction. Thus the finite value \(h\) is at least two.

\subsection{Symmetrization and interpolation}

The masks for \(\mathcal U(D)\) are exactly all Boolean subsets whose sizes belong to \(M(D)\). Average the coefficient vector over all label permutations. Validity is preserved and the norm does not increase. The averaged coefficient depends only on the subset size, so its value on a mask of size \(x\) is

\[
P(x)=\sum_{j=1}^{\min(k,N)}a_j\binom{x}{j},\qquad P(0)=0.
\tag{2.3}\label{eq:2.3}
\]

Exactness requires \(P(m)=1\) for every \(m\in M(D)\). The polynomial \(1-P\) has value one at zero and has \(h\) distinct positive roots. It has degree at least \(h\). At degree \(h\) it must be the product \(Q\) in \eqref{eq:1.4}. Conversely this product gives the required polynomial in the binomial basis, hence a legal formula. The norm of an invariant vector is \(\sum_j\binom Nj|a_j|\). Symmetrization proves \eqref{eq:1.5} and \eqref{eq:1.6}. Inclusion of families proves the maxima in \eqref{eq:1.3} and \eqref{eq:1.5}. The cost maximum is taken at the same depth \(h\) for every family, not at each family's own first feasible depth.

The Cayley adjacency eigenvalue at \(\chi\) is \(2m_\chi-N\). Thus the finite universal depth counts distinct eigenvalues, without multiplicity. A single marking need not have its optimum determined by this spectrum \cite{LL1}.

\subsection{An explicit obstruction made of actual functions}

Assume \(0\notin M(D)\). List \(M(D)=\{m_1<\cdots<m_h\}\), choose a character \(\chi_i\) with count \(m_i\), and define

\[
\lambda_i=\prod_{\ell\ne i}\frac{m_\ell}{m_\ell-m_i},
\qquad f=\sum_i\lambda_i\chi_i.
\tag{2.4}\label{eq:2.4}
\]

Lagrange interpolation at zero yields

\[
f(0)=\sum_i\lambda_i=1,
\qquad\sum_i\lambda_i\binom{m_i}{j}=0\quad(1\le j<h).
\tag{2.5}\label{eq:2.5}
\]

For any original word whose support has size \(j<h\), uniform averaging of its reading over all markings gives

\[
\frac1{N!}\sum_{v\in\mathcal U(D)}A_w^v f
=\frac1{\binom Nj}\sum_i\lambda_i\binom{m_i}{j}=0.
\tag{2.6}\label{eq:2.6}
\]

A common linear formula of depth less than \(h\) would turn the left side into \(f(0)=1\), a contradiction. Equivalently assign \(f/N!\) to every system: the sum of every original reading is zero, while the sum of targets is one. All coefficients are rational, and clearing denominators yields integer functions. The certificate averages across markings; it does not assert that each individual system has zero data for \(f\).

\subsection{The depth-two corollary}

For a symmetric depth-two formula let the singleton and pair coefficients be \(a,b\). If \(b=0\), the coefficient at every direction point is \(a/2\), forcing \(a=0\), which cannot recover the origin. If \(x=d+e\notin D\cup\{0\}\) for two distinct directions, the coefficient at \(f(x)\) is \(b/4\) times the positive number of unordered pairs with sum \(x\), also impossible. Hence every pair sum lies in \(D\cup\{0\}\). This set is an additive subgroup. The subgroup of order two has an empty positive mask; for any larger one, \(M(D)=\{(N-1)/2,N\}\). Solving \eqref{eq:2.3} gives \eqref{eq:1.7}.

For completeness, first combine repeated pairs with their singleton supports and combine the two orderings of each distinct pair. Any feasible depth-two formula then has total support-size-one coefficient \(C_1=3\) and total distinct-pair coefficient \(C_2=-2\): test the constant function and the origin indicator to obtain \(C_1+C_2=1\) and \(C_1/2+C_2/4=1\). Grouping cannot increase cost, so the original cost is at least five. This proves sharpness of every cost-five statement used below.

\section{Price signs and quantitative bounds}

In this section assume \(0\notin M(D)\). Let \(Q_s(x)=\prod_{i=1}^s(1-x/m_i)\) and \(\beta_{s,j}=(-1)^j\Delta^jQ_s(0)\), with zero outside \(0\le j\le s\). Multiplication by \(1-x/m_s\) in the binomial basis, using

\[
x\binom{x}{j}=j\binom{x}{j}+(j+1)\binom{x}{j+1},
\]

gives

\[
\beta_{s,j}=(1-j/m_s)\beta_{s-1,j}
+(j/m_s)\beta_{s-1,j-1}.
\tag{3.1}\label{eq:3.1}
\]

Since the ordered positive integers satisfy \(m_s\ge s\), induction from \(\beta_{0,0}=1\) proves strict positivity on the whole indicated range. At \(j=s\) the second term is positive, at \(j=0\) the value remains one, and the interior first coefficient is positive. This proves the strict alternating signs in Theorem A.

Put \(W_s=\sum_{j=0}^s\binom Nj\beta_{s,j}\). Summing \eqref{eq:3.1}, and using \((j+1)\binom N{j+1}=(N-j)\binom Nj\), yields

\[
\frac{W_s}{W_{s-1}}=1+\frac{N-2\mu_{s-1}}{m_s},\qquad
\mu_{s-1}=\frac{\sum_jj\binom Nj\beta_{s-1,j}}{W_{s-1}}\in[0,s-1].
\tag{3.2}\label{eq:3.2}
\]

Here \(W_0=1\) and \(W_h=1+\kappa_h(\mathcal U(D))\). In particular,

\[
1+\frac{N-2(s-1)}{m_s}\le\frac{W_s}{W_{s-1}}
\le1+\frac{N}{m_s}.
\tag{3.3}\label{eq:3.3}
\]

If \(3h\le N\) and \(3m_1\ge N\), then each ratio lies between \(4/3\) and \(4\), proving \eqref{eq:1.11} whenever these two hypotheses hold. This is a statement about the threshold price; additional depth can change the optimal price.

\section{Transfer beyond the full marking family}

\subsection{Signed layer designs are a sufficient condition}

For a family \(\mathcal F\), suppose that in each layer of size \(m\in M(D)\) there are real weights \(\rho_{m,Z}\) on its actual masks satisfying

\[
\sum_{Z\supseteq S,\ |Z|=m}\rho_{m,Z}
=\frac{\binom m{|S|}}{\binom N{|S|}}
\quad(0\le|S|\le\min(k,N)).
\tag{4.1}\label{eq:4.1}
\]

Then \(\kappa_k(\mathcal F)=\kappa_k(\mathcal U(D))\), allowing infinity. Indeed multiply each actual mask equation by its weight and sum. The coefficients
\(a_j=\binom Nj^{-1}\sum_{|S|=j}c_S\) satisfy every full-layer equation. Their norm is at most \(\sum_S|c_S|\). The reverse inequality follows from family inclusion. Negative design weights cause no norm problem: they average the equations, whereas the norm comparison uses only the original coefficient sums.

Assuming \(0\notin M(D)\), designs through degree \(h-1\) suffice to force depth \(h\); designs through degree \(h\) also force the full threshold price. These are sufficient conditions, not a classification of all families attaining those values. An orbit of a label-permutation group transitive on every required subset size supplies such designs. One must not replace that hypothesis by unqualified transitivity on just the largest size.

\subsection{Proof of Theorem B}

Fix a character mask \(Z\) at the reference marking and any same-size target \(Z'\). Pair the elements of \(Z\setminus Z'\) with those of \(Z'\setminus Z\), giving \(t\) disjoint transpositions. Let \(y\in\{0,1\}^t\) select which are applied. Each label's positive indicator is constant, one switch variable, or its complement. Substitution into the residual \(P-1\) of any formula of depth \(d\le b\), followed by \(y_i^2=y_i\), gives a multilinear polynomial \(R(y)\) of degree at most \(d\).

For every switch set \(T\) with \(|T|\le d\), its marking actually belongs to \(\mathcal B_b\), so the residual is zero there. The coefficient of a monomial indexed by \(S\), \(|S|\le d\), is its finite difference

\[
\sum_{T\subseteq S}(-1)^{|S|-|T|}R(\mathbf1_T)=0.
\tag{4.2}\label{eq:4.2}
\]

All coefficients vanish. In particular the residual is zero with all switches active, which realizes \(Z'\). Applying this to every character establishes validity on every full-layer mask. The same original coefficient vector has therefore been retained throughout. This proves equality of feasible sets and \eqref{eq:1.8}.

Assume \(0\notin M(D)\) and \(b<h\). One may also obtain an explicit original-function obstruction for \(\mathcal B_b\). For the switch cube, evaluation at the all-one point on polynomials of degree at most \(b\) is the signed sum of evaluations at \(|T|\le b\), with coefficient

\[
\sum_{T\subseteq J\subseteq[t],\ |J|\le b}(-1)^{|J|-|T|}.
\tag{4.3}\label{eq:4.3}
\]

This follows by summing \eqref{eq:4.2} over all possible monomials. The coefficients sum to one. Averaging \eqref{eq:4.3} over each target layer supplies signed designs on actual marking-character pairs. Applying the Lagrange construction to any \(b+1\) positive sizes gives actual functions whose original reading sums vanish through depth \(b\) and whose target sum is one. Thus the low-degree obstruction is not an abstract vector without a realization in the model.

\section{Individual rigidity of the dense graph family}

\subsection{Triangle-preserving edge maps lift to vertex maps}

We first prove a general lemma. Let \(J\) be a simple loopless graph on \(n\) vertices with complement maximum degree at most \(d\), and assume \(n>4(d+1)\). Every map \(E(J)\to E(J)\) taking each triangle to a triangle is induced by a graph endomorphism of \(J\).
The five-clique argument is related to the lifting method for tension-continuous edge maps in \cite[Lem.~11 and Thm.~13]{NS}. We assume only preservation of triangles and give the proof for this hypothesis.

Every set of at most four vertices has a common neighbor outside that set: the union of their closed non-neighborhoods has size at most \(4(d+1)<n\). In particular every clique of size at most four extends to a five-clique.

On any five-clique, the four edges through a fixed vertex have four distinct, pairwise intersecting images. Four distinct two-element sets which intersect pairwise have a common element. To verify this, start with \(ab,ac\); a set avoiding \(a\) must be \(bc\), and then no fourth distinct set can meet all three. The images are thus a star with four distinct leaves. Each remaining edge image is forced by the appropriate triangle. This produces a unique injective map of the five vertices. Two such maps agree on the vertices of a shared triangle.

Fix a vertex \(x\) and any two of its neighbors \(u,v\). Choose a common neighbor \(y\) of \(x,u,v\), then a common neighbor \(z\) of \(x,u,v,y\). The four-cliques \(x,u,y,z\) and \(x,v,y,z\) extend to five-cliques and share the triangle \(x,y,z\). Thus the images of \(xu,xv\) intersect. The entire image of the star at \(x\) is pairwise intersecting and contains the four distinct images from a five-clique through \(x\). It has a unique common center \(p(x)\). Every edge lies in a five-clique, so for an edge \(xy\) these centers are distinct and its image is \(p(x)p(y)\). This is the desired vertex homomorphism. Conversely vertex homomorphisms induce triangle-preserving edge maps. Agreement on one unordered edge alone would not suffice; the common triangles above resolve its endpoint ambiguity.

For the binary edge directions, three distinct directions sum to zero exactly when their edges form a triangle. Hence the lemma applies directly to ternary-relation self-maps; no preliminary assumption about preservation of all cycle relations is needed.

\subsection{The complement of the two-chord cycle is an asymmetric core}

The four degree-three vertices of \(F_n\) are exactly \(0,3,7,12\), and its edges joining degree-three vertices are precisely the two added chords. Any automorphism therefore preserves the chords and the original cycle. The successive gaps between these four vertices have distinct lengths \(3,4,5,n-12\). A cycle automorphism preserving them fixes every gap, then its endpoints and every vertex. Consequently \(\operatorname{Aut}(F_n)=\operatorname{Aut}(H_n)=\{1\}\).

The graph \(F_n\) has no triangle or four-cycle. A cycle with one chord must traverse one of the original paths between that chord's endpoints, both of length at least seven. A cycle with two chords requires two paths between distinct special vertices, each of length at least three. A cycle with no chord is the original \(n\)-cycle. Thus an independent set of \(H_n\) has at most two vertices, and \(\chi(H_n)\ge m+1\). After deleting any one vertex, the remaining cycle path in \(F_n\) has a perfect matching. Its \(m\) edges give an \(m\)-coloring of the corresponding deletion of \(H_n\). A non-surjective endomorphism of \(H_n\) would have image in such a deletion, contradicting the chromatic lower bound. Every endomorphism is therefore an automorphism, hence the identity.

Apply the preceding lifting lemma with \(d=3\). Every ternary-relation self-map of the direction table is the identity. Conjugating by any marking proves the individual assertion in Theorem C. A pair of compatible additive maps to and from a model with fewer labels would compose to such an endomorphism; its label map would be the identity, forcing the outgoing map to be injective. Thus that type of smaller realization is also excluded.

\subsection{Graph and matroid connectivity}

The minimum degree of \(H_n\) is \(n-4\), and removing the neighborhood of such a vertex disconnects it. Conversely, deleting fewer than \(n-4\) vertices leaves at least five. If the remaining graph is disconnected, divide its components into two nonempty sides. Every cross-edge belongs to \(F_n\). A singleton side would force a vertex degree at least four in \(F_n\); two sides of size at least two would give a four-cycle in \(F_n\). Both are impossible. Hence the vertex connectivity is exactly \(n-4\).

The edge directions are distinct, nonzero, and span the even-weight subspace because paths telescope. The triangle hypergraph is connected: any two edges through \(x\), say \(xu,xv\), can be linked through \(xy\) for a common neighbor \(y\) of \(x,u,v\); graph connectivity then links all edges. This remains true after deleting any edge, since the complement maximum degree becomes at most four and \(n>3(4+1)\); the graph remains connected as well.

For any nontrivial bipartition of the directions, a triangle with both colors has its minority edge vector in the intersection of the two color spans. Connectivity ensures such a triangle, so that intersection has dimension at least one. If both color classes have at least two edges but their spans intersect in only a binary line, every mixed triangle has the same minority edge \(e\), the unique nonzero vector on that line. After deleting \(e\), both colors remain and no mixed triangle remains, contradicting the triangle connectivity after deletion. The intersection dimension is at least two. These are the one- and two-separation exclusions for a simple three-connected binary matroid.

\section{Exact cut sizes, universal depth and transversal}

\subsection{The cut intervals}

Represent a cut by \(S\subseteq V(H_n)\), taking its complement if necessary so that \(j=|S|\le m\). For nonempty \(S\), let \(b\) be its number of runs around the cycle and \(c\in\{0,1,2\}\) the number of added chords crossing the cut. Then

\[
|\delta_{H_n}(S)|=j(n-j)-2b-c,\qquad1\le b\le j.
\tag{6.1}\label{eq:6.1}
\]

For \(j=0\) the only value is zero; for \(j=1\) the values are \(n-4,n-3\). For every \(2\le j\le m\), the values are exactly

\[
I_j=[j(n-j)-2j-2,\ j(n-j)-2]\cap\mathbb Z.
\tag{6.2}\label{eq:6.2}
\]

Here is an explicit proof of every integer's attainability. Use a prefix on vertices \(0,\ldots,12\) and a tail on \(13,\ldots,2m\), of length \(2m-12\ge m\).

\par\noindent\textup{(i)}\enspace To realize \(c=0,b=1\), take \(j\) consecutive tail vertices.\par
\par\noindent\textup{(ii)}\enspace For \(c=0,2\le b\le j\), put \(t=\min(b,6)\), choose \(t\) members of \(\{1,3,6,8,10,12\}\), including \(3,12\), and leave all other prefix vertices out. For \(c=1,1\le b\le j\), instead choose \(t\) members of \(\{2,4,6,8,10,12\}\), including \(12\). In either case the prefix has exactly \(t\) runs, vertex \(0\) is absent and vertex \(12\) is present. Let \(u=j-t\), \(z=b-t\). In the tail, append \(u-z\) consecutive ones followed by \(z\) copies of the pair \(01\), then zeros. This adds \(u\) vertices and exactly \(z\) new runs. Its length is \(u+z\): when \(z=0\) it is at most \(m\), and when \(z>0\), \(t=6\) and \(u+z=j+b-12\le2m-12\). Thus all indicated choices are valid.\par
\par\noindent\textup{(iii)}\enspace To realize \(c=2,b=j\), take any \(j\)-subset of \(\{0,2,\ldots,2m-2\}\) containing \(0,12\). It is independent on the cycle and crosses both chords.\par

These constructions realize every integer \(2b+c\) from \(2\) through \(2j+2\), proving \eqref{eq:6.2}. The condition \(n\ge25\) is used in the tail length; no assertion for smaller parameters is needed here.

Write \(u_j=j(n-j)-2\) for the upper endpoints. Both lower and upper endpoints in \eqref{eq:6.2} are nondecreasing. Adding the interval for \(j\ge2\) contributes exactly
\(\min\{2j+1,n-2j+1\}\) new integers, by either disjointness or overlap with the preceding interval. The cases \(j=0,1\) supply three values. For \(m=2t\) and \(m=2t+1\), the first summand is the smaller one up to \(j=t\); the totals are \(2t^2+3t\) and \(2t^2+5t+2\), respectively.

\[
|\{|\delta_{H_n}(S)|:S\subseteq V(H_n)\}|
=3+\sum_{j=2}^{m}\min(2j+1,n-2j+1)
=\frac{m(m+3)}2.
\tag{6.3}\label{eq:6.3}
\]

\subsection{Characters and the threshold price}

A character of the even-weight space is represented by a vertex subset, modulo taking its complement. Its value on \(e_u+e_v\) is negative exactly when \(uv\) crosses the cut. Consequently

\[
M(D_n)=\{N-|\delta_{H_n}(S)|:S\subseteq V(H_n)\}.
\tag{6.4}\label{eq:6.4}
\]

The largest cut, from \eqref{eq:6.2}, has \(m(m+1)-2\) edges. Therefore the smallest positive count is

\[
m_1=m^2-2m-1>0.
\tag{6.5}\label{eq:6.5}
\]

Theorem A and \eqref{eq:6.3} prove the exact depth. Moreover

\[
N-3h_n=\frac{m^2-11m-6}{2}\ge0,
\qquad3m_1-N=m(m-5)\ge0
\quad(m\ge12).
\tag{6.6}\label{eq:6.6}
\]

Section 3 now proves \eqref{eq:1.11}. Since \(h_n>N/4\) and \(h_n\le N/3\), one may also record

\[
(4/3)^{N/4}-1\le\kappa_{h_n}(\mathcal U(D_n))\le4^{N/3}-1.
\tag{6.7}\label{eq:6.7}
\]

Each edge is in a triangle. On any such triangle the formula \(A_a+A_b+A_c-2A_{ab}=\operatorname{ev}_0\), displayed again in \eqref{eq:7.1}, has cost five; Section 2.4 gives the matching lower bound for each individual marking. Depth one cannot recover: set \(f(0)=1\), \(f(d)=-1\) at every direction, so every singleton observation is zero.

\subsection{The exact triangle transversal}

The minimum size of a triangle transversal is \(N\) minus the maximum edge count of a triangle-free spanning subgraph. Every bipartite subgraph lies in a cut, so its largest possible edge count is \(m(m+1)-2\), and the maximum cut attains it.

For clarity, the classical triangle-free bound on \(r\) vertices is \(\lfloor r^2/4\rfloor\). The empty graph is immediate. For \(r>0\), each edge \(uv\) has endpoints with disjoint neighborhoods, so \(d(u)+d(v)\le r\). Summing gives \(\sum_vd(v)^2\le r e\), while Cauchy gives \(\sum_vd(v)^2\ge4e^2/r\).

If a triangle-free subgraph on \(2m+1\) vertices is not bipartite, take its shortest odd cycle, of length \(2r+1\ge5\). It is chordless: a chord would give a shorter odd cycle. Each outside vertex has at most \(r\) neighbors on the cycle because those neighbors are independent there. The remaining \(2(m-r)\) vertices span at most \((m-r)^2\) edges. Thus

\[
e\le2r+1+2r(m-r)+(m-r)^2
=m^2+1-r(r-2)\le m^2+1<m(m+1)-2.
\tag{6.8}\label{eq:6.8}
\]

This is the odd-order case of the bound of Erd\H{o}s and Gallai, found independently by Andr\'asfai; see \cite[Lem.~1, p.~123]{EG}. Hence a maximum triangle-free subgraph of \(H_n\) is attained by a maximum cut, and \eqref{eq:1.12} follows. In this family the triangle transversal equals the minimum positive character count.

\section{Local agreement and sharp blind recovery}

We prove a statement valid for any binary direction table containing a triangle, with \(q\ge2\). Let \(\tau\) be the least number of labels meeting every triangle. A marking in \(\mathcal B_b\) moves at most \(2b\) labels. Therefore any \(q\) markings with \(2bq<\tau\) leave a whole reference triangle fixed pointwise. On its labels \(a,b,c\), the common formula

\[
R=A_a+A_b+A_c-2A_{ab}
\tag{7.1}\label{eq:7.1}
\]

has depth two and cost five. The lower bound from Section 2.4 is universal, hence this cost is optimal.

For the entire finite family choose, for every pair \(s,t\), a cost-five formula \(R_{st}=R_{ts}\), including the diagonal pairs. Define on all original-coordinate data vectors

\[
T(y)=\max_s\min_t R_{st}(y).
\tag{7.2}\label{eq:7.2}
\]

If \(y\) actually comes from system \(u\), every entry in row \(u\) is the correct target, and every other row has that target in column \(u\). Thus \eqref{eq:7.2} recovers exactly. Every \(R_{st}\) is five-Lipschitz for the maximum norm. Finite minima and maxima preserve that bound, so \(T\) is globally five-Lipschitz.

For the lower bound, in any one system let \(f(0)=5\) and \(f(x)=-3\) elsewhere. A singleton or repeated pair reads \(1\), and any distinct pair reads \(-1\). Comparing this data with zero forces any exact decoder's Lipschitz constant to be at least five. Under coordinate errors of radius \(\varepsilon>0\), the two inputs \(\varepsilon f\) and \(-\varepsilon f\) can both produce data zero. Their targets differ by \(10\varepsilon\), so every decoder has worst error at least \(5\varepsilon\). Formula \eqref{eq:7.2} gives the matching upper bound. Depth one fails already in each individual system, as noted above.

Apply these facts with \eqref{eq:1.12}–\eqref{eq:1.13}. We have \(2bq<\tau_n\) and \(b\ge1\). Also \(\tau_n<N/2\) and \(h_n>N/4\), so \(b<h_n\) for \(q\ge2\). Theorem B supplies \(d(\mathcal B_b)\ge b+1\), while the full formula gives the upper bound \(h_n\). For fixed \(q\),

\[
\frac{b+1}{N}\longrightarrow\frac1{4q},
\qquad\frac{h_n}{N}\longrightarrow\frac14.
\tag{7.3}\label{eq:7.3}
\]

This proves Theorem D. When \(q\) grows with \(n\), the finite bounds still hold, but a fixed positive linear lower ratio is not asserted.

For example, take \(n=25\) and \(q=2\). There are \(273\) directions, the largest cut has \(154\) edges, and the triangle transversal has size \(119\). Here \(b=29\): any two allowed markings share a cost-five rule, but the whole transposition family has common linear depth between \(30\) and \(90\). The number \(90\) is exact for the \emph{full} relabeling orbit.

\section{An additional bounded-depth blind upper bound for the full family}

For the full family, the shared-fixed-triangle argument need not apply. There is nonetheless a general depth-three bound whenever a chosen label belongs to a triangle in every marking. In two markings let these triangles have averaging operators \(X,Y,A\) and \(X,U,B\). Character evaluation of the triangle relations gives

\[
(I-X)(I-Y-A)=0\quad\text{in the first marking},
\qquad (I-X)(I-U-B)=0\quad\text{in the second}.
\]

By commutativity,

\[
P=I-(I-X)(I-Y-A)(I-U-B)
\tag{8.1}\label{eq:8.1}
\]

is a common formula at depth at most three and cost at most \(2\cdot3\cdot3-1=17\). The two constants cancel, leaving only nonempty words. Cross-marking label overlaps cause no problem: repetitions are legal and grouping only reduces cost. Applying the maximum–minimum construction with these pairwise formulas yields a blind depth-three decoder with Lipschitz constant at most seventeen for \(\mathcal U(D_n)\). Here three and seventeen are upper bounds; their sharpness for this full family is not proved.

\section{What remains open}
The two marking families on the same direction set answer different questions. We know the exact depth and the exponential threshold cost for the full orbit; for the transposition family we know a linear-order interval for its depth and an optimal blind constant at depth two. Determining the latter family's exact linear depth and threshold cost remains open. The maximum--minimum formula gives no efficient evaluation algorithm. Nor does the construction determine the smallest number of directions in a deletion-minimal obstruction with specified connectivity. For nonsymmetric families the Boolean separation test is exact, but the signed designs of Section~4 are only sufficient for attaining the full-orbit bounds.
\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.
\medskip\noindent When using a result from this paper, please cite the relevant theorem and the version of the paper used.

\end{document}